\documentclass[12pt]{amsart}
\usepackage{amsmath}
\usepackage{amsfonts}
\usepackage{amssymb}
\usepackage{geometry}
\usepackage{mathrsfs}
\usepackage{url}
\usepackage{hyperref}
\usepackage{cite}
\usepackage{amsrefs}
\usepackage{indentfirst}
\usepackage{epsfig}
\usepackage{graphicx}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lem}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{rem}[theorem]{Remark}
\begin{document}
\title[]{Multiple sums on the M\"{o}bius and Liouville functions}
\author[]{Huan Xiao}
\address{School of Artificial Intelligence, Zhuhai City Polytechnic, Zhuhai, China}
\email{xiaogo66@outlook.com}
\curraddr{}
\subjclass[2020]{11A25}
\keywords{M\"{o}bius function, Liouville function, lcm sums}

\begin{abstract}
Let $ \mu(n) $ and $ \lambda(n) $ be the M\"{o}bius and Liouville functions respectively. We prove some multiple sum identities on them. For example a special case is
\[\sum_{a,b\geq 1}\dfrac{\mu(a)\mu(b)}{[a,b]^{1+\varepsilon}}=\dfrac{1}{\zeta(1+\varepsilon)}\]
where $ \varepsilon>0 $ and $ [a,b] $ is the least common multiple of $ a $ and $ b $.
\end{abstract}

\maketitle

\section{Introduction} 
Throughout we let $ \mu(n) $ and $ \lambda(n) $ be the M\"{o}bius and Liouville functions respectively. Let $ \zeta(s) $ be the Riemann zeta function. By $[a_1, \cdots, a_k]$ we mean the least common multiple (lcm) of $a_1, \cdots, a_k$.\par

In 1983 F. Dress, H. Iwaniec, and G. Tenenbaum \cite{dit} studied the sums
\begin{equation}\label{1.1} 
M(n,z):=\sum_{d|n,\,d\leq z}\mu(d),\quad S(z):=\sum_{a,b\leq z}\dfrac{\mu(a)\mu(b)}{[a,b]}.
\end{equation}
It is clear that
\begin{equation}\label{1.2} 
\sum_{n\leq x}M(n,z)^2=xS(z)+O(z^2).
\end{equation}
Dress, Iwaniec, and Tenenbaum \cite{dit} showed that $ S(z) $ converges to a constant and they gave the upper bound 
\begin{equation}
\sum_{a,b\geq 1}\dfrac{\mu(a)\mu(b)}{[a,b]}<0.947.
\end{equation}
Recently O. Ramar\'{e} and S. Z. Alterman \cite{rz} improved on the above bound to
\begin{equation}\label{1.4} 
\sum_{a,b\geq 1}\dfrac{\mu(a)\mu(b)}{[a,b]}<0.4664,
\end{equation}
and they also gave upper bound for 
$$ \sum_{a,b\geq 1}\dfrac{\mu(a)\mu(b)}{[a,b]^{1+\varepsilon}} $$ when $ \varepsilon $ is small.\par
For the background and arithmetic applications of the sum $ S(z) $ one may consult the references in \cites{dit, bdt, rz}.\par

In this note we study another type of sums on M\"{o}bius and Liouville functions. To this end we need a formula of Lehmer on sums over lcm of integers. Let $f_1, \cdots, f_k$ be arithmetic functions and let
\begin{equation}\label{1.5} 
F(n):=\sum_{[a_1,\cdots,a_k]=n}f_1(a_1)\cdots f_k(a_k).
\end{equation}
By \eqref{1.5} we have 
\begin{equation}\label{1.51} 
\sum_{n\leq z}\dfrac{F(n)}{n^s}=\sum_{n\leq z}\sum_{[a_1,\cdots,a_k]=n}\dfrac{f_1(a_1)\cdots f_k(a_k)}{[a_1, \cdots, a_k]^s}.
\end{equation}
Taking $ z=\infty $ and if the series
\begin{equation}\label{1.52} 
\sum_{n\geq 1}\sum_{[a_1,\cdots,a_k]=n}\dfrac{f_1(a_1)\cdots f_k(a_k)}{[a_1, \cdots, a_k]^s}
\end{equation}
is \emph{absolutely convergent} we have
\begin{equation}\label{1.6} 
\sum_{n\geq 1}\dfrac{F(n)}{n^s}=\sum_{n\geq 1}\sum_{[a_1,\cdots,a_k]=n}\dfrac{f_1(a_1)\cdots f_k(a_k)}{[a_1, \cdots, a_k]^s}=\sum_{a_1,\cdots,a_k\geq 1}\dfrac{f_1(a_1)\cdots f_k(a_k)}{[a_1, \cdots, a_k]^s}
\end{equation}
where the latter equality follows from the absolute convergence of the series \eqref{1.52} and thus rearrangement of terms of the series is applicable.\par 
Sums of the form \eqref{1.5} over lcm of integers was firstly studied by von Sterneck \cite{von} in 1894. Later in 1931 it was studied by Lehmer \cites{le1,le2}  in detail. In particular Lehmer \cite{le2} showed that for any arithmetic function $f $, we have
\begin{equation}\label{1.7} 
\sum_{[a_1, \cdots, a_k] = n} f(a_1) \cdots f(a_k) = \sum_{d \mid n} \mu(n/d) \left(\sum_{\delta \mid d} f(\delta)\right)^k.
\end{equation}
Recently Fan, Kobayashi and Molnar \cite{fkm} used this to study a family of analogues of the Robin criterion for the Riemann hypothesis.

\section{Preliminaries}
Let $ d(n)=\sum_{d|n}1 $ be the divisor function and let
\begin{equation}
H(n)=\sum_{[a_1,\cdots,a_k]=n}1.
\end{equation}
The following elementary result is fundamental for our purpose.
\begin{lem}\label{lem2.1} 
Let $ \varepsilon>0 $. The Dirichlet series
\begin{equation}
\sum_{n\geq 1}\dfrac{H(n)}{n^{s}}
\end{equation}
is absolutely convergent for $ \Re(s)>1 $.
\end{lem}
\begin{proof}
This is because
\begin{equation}
H(n)=\sum_{[a_1,\cdots,a_k]=n}1\ll \sum_{a_1|n}\cdots\sum_{a_k|n}1=d^{k}(n)\ll n^{\varepsilon}.
\end{equation}
\end{proof}
We also need the following result of Lehmer.
\begin{lem}
Let $ g(n) $ be an arithmetic function, then
\begin{equation}\label{4.1}  
\sum_{[a, b]=n}\mu(a)g(b)=\mu(n)g(1).
\end{equation}
\end{lem}
\begin{proof}
This is \cite[p.853, Corollary]{le2}. See also \cite[p.852, Theorem 17]{le2}.
\end{proof}

\section{Main results}
In this paper we prove following multiple sum identities.
\begin{theorem}\label{thm1}
Let $ k\geq 2$ be an integer and let $ s $ be a complex number with real part $ \Re(s)>1 $. We have
\begin{equation}
\sum_{a_1,\cdots,a_k\geq 1}\dfrac{\mu(a_1)\cdots \mu(a_k)}{[a_1, \cdots, a_k]^s}=\sum_{n\geq 1}\dfrac{\mu(n)}{n^s}=\dfrac{1}{\zeta(s)}.
\end{equation}
In particular for $ \varepsilon>0 $,
\begin{equation}\label{1.9} 
\sum_{a,b\geq 1}\dfrac{\mu(a)\mu(b)}{[a,b]^{1+\varepsilon}}=\dfrac{1}{\zeta(1+\varepsilon)}.
\end{equation}
\end{theorem}
\begin{proof}
Here
\begin{equation} 
F_{\mu}(n):=\sum_{[a_1,\cdots,a_k]=n}\mu(a_1)\cdots \mu(a_k), 
\end{equation}
and we have
\begin{equation}
\left|\sum_{[a_1,\cdots,a_k]=n}\mu(a_1)\cdots \mu(a_k)\right|\leq\sum_{[a_1,\cdots,a_k]=n}1.
\end{equation}
Together with Lemma \ref{lem2.1} we see the series
\[\sum_{n\geq 1}\sum_{[a_1,\cdots,a_k]=n}\dfrac{\mu(a_1)\cdots \mu(a_k)}{[a_1, \cdots, a_k]^s}\]
is absolutely convergent for $ \Re(s)>1 $. By \eqref{1.6} and \eqref{1.5} we have
\begin{equation} 
\sum_{a_1,\cdots,a_k\geq 1}\dfrac{\mu(a_1)\cdots \mu(a_k)}{[a_1, \cdots, a_k]^s}=\sum_{n\geq 1}\dfrac{F_{\mu}(n)}{n^s}.
\end{equation}
It follows from \eqref{1.7} that
\begin{equation}
F_{\mu}(n)=\sum_{d \mid n} \mu(n/d) \left(\sum_{\delta \mid d} \mu(\delta)\right)^k.
\end{equation}
Since
\begin{equation} 
\sum_{\delta \mid d} \mu(\delta)=\begin{cases}
1,& d=1;\\ 0, & d>1. \end{cases}
\end{equation}
One sees that
\begin{equation}
F_{\mu}(n)=\mu(n)
\end{equation}
and thus
\begin{equation} 
\sum_{a_1,\cdots,a_k\geq 1}\dfrac{\mu(a_1)\cdots \mu(a_k)}{[a_1, \cdots, a_k]^s}=\sum_{n\geq 1}\dfrac{\mu(n)}{n^s}=\dfrac{1}{\zeta(s)}
\end{equation}
for $ \Re(s)>1 $.
\end{proof}

\begin{rem}
Theorem \ref{thm1} does not hold for $ s=1 $, that is
\[\sum_{a,b\geq 1}\dfrac{\mu(a)\mu(b)}{[a,b]}\neq\dfrac{1}{\zeta(1)}=0.\]
The reason is that 
\[\sum_{n\geq 1}\sum_{[a,b]=n}\dfrac{\mu(a)\mu(b)}{[a,b]}\]
is not absolutely convergent and thus \eqref{1.6} is not applicable and
\[\sum_{a,b\geq 1}\dfrac{\mu(a)\mu(b)}{[a,b]}\neq\sum_{n\geq 1}\dfrac{\mu(n)}{n}=0.\]
Indeed it is known \cite{dit} that 
\[\sum_{a,b\geq 1}\dfrac{\mu(a)\mu(b)}{[a,b]}>0\]
and according to \cite{rz}, Helfgott computed above series precisely its first four decimals.
\end{rem}

Next for the Liouville function we have
\begin{theorem}\label{thm2}
Let $ k\geq 2$ be an integer and let $ s $ be a complex number with real part $ \Re(s)>1 $. Then
\begin{equation}
\sum_{a_1,\cdots,a_k\geq 1}\dfrac{\lambda(a_1)\cdots \lambda(a_k)}{[a_1, \cdots, a_k]^s}=\sum_{n\geq 1}\dfrac{\lambda(n)}{n^s}=\dfrac{\zeta(2s)}{\zeta(s)}.
\end{equation}
In particular for $ \varepsilon>0 $,
\begin{equation}\label{1.11} 
\sum_{a_1,\cdots,a_k\geq 1}\dfrac{\lambda(a_1)\cdots \lambda(a_k)}{[a_1, \cdots, a_k]^{1+\varepsilon}}=\dfrac{\zeta(2+2\varepsilon)}{\zeta(1+\varepsilon)}.
\end{equation}
\end{theorem}
\begin{proof}
Here
\begin{equation} 
F_{\lambda}(n):=\sum_{[a_1,\cdots,a_k]=n}\lambda(a_1)\cdots \lambda(a_k),
\end{equation}
and we have
\begin{equation}
\left|\sum_{[a_1,\cdots,a_k]=n}\lambda(a_1)\cdots \lambda(a_k)\right|\leq\sum_{[a_1,\cdots,a_k]=n}1.
\end{equation}
Together with Lemma \ref{lem2.1} we see the series
\[\sum_{n\geq 1}\sum_{[a_1,\cdots,a_k]=n}\dfrac{\lambda(a_1)\cdots \lambda(a_k)}{[a_1, \cdots, a_k]^s}\]
is absolutely convergent for $ \Re(s)>1 $. By \eqref{1.6} and \eqref{1.5} we have
\begin{equation} 
\sum_{a_1,\cdots,a_k\geq 1}\dfrac{\lambda(a_1)\cdots \lambda(a_k)}{[a_1, \cdots, a_k]^s}=\sum_{n\geq 1}\dfrac{F_{\lambda}(n)}{n^s}.
\end{equation}
It follows from \eqref{1.7} that
\begin{equation}
F_{\lambda}(n)=\sum_{d \mid n} \mu(n/d) \left(\sum_{\delta \mid d} \lambda(\delta)\right)^k.
\end{equation}
Since
\begin{equation} 
\sum_{\delta \mid d} \lambda(\delta)=\begin{cases}
1,& d\; \text{is a square};\\ 0, & \text{otherwise}. \end{cases}
\end{equation}
One sees that
\begin{equation}
F_{\lambda}(n)=\sum_{d^{2}\mid n}\mu\left(\dfrac{n}{d^{2}}\right)=\lambda(n)
\end{equation}
and thus
\begin{equation} 
\sum_{a_1,\cdots,a_k\geq 1}\dfrac{\lambda(a_1)\cdots \lambda(a_k)}{[a_1, \cdots, a_k]^s}=\sum_{n\geq 1}\dfrac{\lambda(n)}{n^s}=\dfrac{\zeta(2s)}{\zeta(s)}
\end{equation}
for $ \Re(s)>1 $.
\end{proof}

For the mixed case we have
\begin{theorem}\label{thm3}
Let $ g(n) $ be an arithmetic function and let $ s $ be a complex number such that 
\[\sum_{n\geq 1}\sum_{[a,b]=n}\dfrac{\mu(a)g(b)}{[a, b]^s}\]
is absolutely convergent. Then
\begin{equation}
\sum_{a,b\geq 1}\dfrac{\mu(a)g(b)}{[a,b]^{s}}=g(1)\sum_{n\geq 1}\dfrac{\mu(n)}{n^s}=\dfrac{g(1)}{\zeta(s)}.
\end{equation}
In particular for $ \varepsilon>0 $,
\begin{equation}
\sum_{a,b\geq 1}\dfrac{\mu(a)\lambda(b)}{[a,b]^{1+\varepsilon}}=\dfrac{1}{\zeta(1+\varepsilon)}.
\end{equation}
\end{theorem}
\begin{proof}
Here
\begin{equation}\label{4.2}  
F_{\mu g}(n):=\sum_{[a, b]=n}\mu(a)g(b).
\end{equation}
Let $ s $ be such that
\[\sum_{n\geq 1}\dfrac{F_{\mu g}(n)}{n^s}=\sum_{n\geq 1}\sum_{[a,b]=n}\dfrac{\mu(a)g(b)}{[a, b]^s}\]
is absolutely convergent. Then by \eqref{1.6} and \eqref{1.5} we have
\begin{equation} 
\sum_{a,b\geq 1}\dfrac{\mu(a)g(b)}{[a,b]^{s}}=\sum_{n\geq 1}\dfrac{F_{\mu g}(n)}{n^s}.
\end{equation}
Together with \eqref{4.2} and \eqref{4.1} we have
\begin{equation} 
\sum_{a,b\geq 1}\dfrac{\mu(a)g(b)}{[a,b]^{s}}=g(1)\sum_{n\geq 1}\dfrac{\mu(n)}{n^s}=\dfrac{g(1)}{\zeta(s)}.
\end{equation}
The proof is complete.
\end{proof}

\subsection*{Acknowledgements}
I thank Olivier Ramar\'{e} and G\'{e}rald Tenenbaum for their helpful comments on an earlier draft of this paper.

\end{document}